\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.78in,headheight=15pt,headsep=19pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,62,86}
\definecolor{tone}{RGB}{71,83,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,filecolor=ink,
 pdftitle={Projection dimensions of tensor powers over field extensions},
 pdfauthor={Apollo Huang},pdfsubject={Mathematics preprint. See the research process and verification statement for AI contributions.},bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\prb}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\gr}{\operatorname{Gr}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\spann}{\operatorname{span}}
\newcommand{\bin}{\operatorname{Bin}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\newcommand{\RelatedID}{2701.00026v1}
\newcommand{\PairLink}[1]{\href{https://hexagonmath.org/\RelatedID}{#1}}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Projection dimensions of tensor powers\\[4pt]
over field extensions\par}
\vspace{.7em}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Apollo Huang\footnote{%
\href{mailto:apollo@gradprop.org}{apollo@gradprop.org}}\par}
\endgroup
\end{center}
\vspace{.4em}
\begin{abstract}
Given a finite list spanning $F^r$ over a field extension $F/k$, we
minimize the $k$-dimension retained by an $F$-linear quotient of rank
$i$ on its ordered tensor products of length $n$. Write $M=r^n$.
If the Pl\"ucker closure has dimension $d$ and degree $\Delta$, the
minimum per output is asymptotic to $\Delta(n/r)^d/d!$ whenever
$\log(M/i)=o(n)$. Relative to this scale, the deficit is
$O(\sqrt{\log(eM/i)/n})$ and one flag bounds the excess by $O(1/n)$
at every rank. The deficit order is sharp for $i\le M/2$ in the
worst case. The two-sided error is $O(1/n)$ when
$M-i=O(M/\sqrt{n\log n})$. This range is sharp in the worst case,
and the upper order is attained at every rank by one system for
each $r\ge2$ and $d\ge1$. A normalized Euler polynomial computes
the mixed dimensions exactly above a uniform determinant twist.
For $r\ge2$ the optimal exponential threshold below it is $(r-1)/r$, with a
polynomial factor at the endpoint. The results hold in every characteristic.
\end{abstract}

\begin{quotation}
\small\noindent\textbf{Contributions.} Apollo Huang directed the research and read the results of v1.
AI systems generated most of the text and substantial parts of the proofs.
Huang has not checked every proof. See \hyperref[sec:methods]{Research process and verification}.

\smallskip\noindent\textit{Related preprint.} \PairLink{Projection dimensions on curves and the refined slope theorem}.
\end{quotation}

\section{The projection problem}\label{sec:intro}
Let $F/k$ be a field extension and let $\pi:F^m\twoheadrightarrow F^r$
be a surjection, with $1\le r\le m$. For $n\ge1$ put $M=r^n$ and
\[
 R_n=\pi^{\otimes_F n}(k^{m^n})\subseteq (F^r)^{\otimes_F n}\simeq F^M.
\]
Thus $R_n$ is the $k$-span of the ordered products of the columns of $\pi$.
For example, the row $(1,t)$ over $k(t)$ gives $\dim_k R_n=n+1$,
even though there are $2^n$ input words. For several output coordinates
we ask how much of this dimension survives a quotient. Define
\begin{equation}\label{eq:w}
 w_i(n)=\min_{P:F^M\twoheadrightarrow F^i}\dim_k PR_n
 =\dim_k R_n-\max_{\codim_F L=i}\dim_k(R_n\cap L).
\end{equation}
The maps $P$ are $F$-linear. Both extrema are attained since the possible
dimensions form a nonempty finite set.

Let $Y\subseteq\gr_r(k^m)$ be the closure over $k$ of the quotient
point represented by $\pi$. Use the Pl\"ucker embedding throughout.
Write
\[
 d=\dim Y,\qquad \Delta=\deg Y,\qquad
 c=\Delta/d!,\qquad H_n=c(n/r)^d.
\]
In particular a closed point contributes its residue field degree.
All implicit constants below may depend on the fixed system over $k$.

\begin{theorem}\label{thm:main}
There are constants $C_1,C_2$ such that for all $n\ge 1$ and
$1\le i\le M$,
\begin{equation}\label{eq:main}
 1-C_1\sqrt{\frac{\log(eM/i)}{n}}
 \ \le\ \frac{w_i(n)}{iH_n}\ \le\ 1+\frac{C_2}{n}.
\end{equation}
For each $n$ one can choose a basis of $(F^M)^*$ such that taking its
first $i$ rows realizes the upper inequality for every $i$.
\end{theorem}

Here and below $\log$ denotes the natural logarithm. The lower
estimate controls \emph{every} quotient, while the flag need not attain
the minima. The displayed lower bound is positive precisely when
$i>eM\exp(-n/C_1^2)$ for $C_1>0$. In particular
$w_i(n)\sim iH_n$ for $\log(M/i)=o(n)$. The estimate alone does not
give this limit at ranks $M^\theta$ with fixed $0<\theta<1$ and $r>1$.
In the split example of
Section~\ref{sec:sharp}, $w_1(n)=1$ for $d\ge1$. At the other end,
\eqref{eq:main} alone allows a deficit of order $n^{-1/2}$ at $i=M$.
We obtain a stronger estimate by counting the discarded directions.

\paragraph{The range near full rank.}
For $0<x\le1$ put $B(x)=x\sqrt{\log(e/x)}$ and set $B(0)=0$.
If $q=M-i\le M/2$, then
\[
 \left|\frac{w_i(n)}{iH_n}-1\right|
 \le C\left(\frac1n+\frac{B(q/M)}{\sqrt n}\right).
\]
Thus $q=O(M/\sqrt{n\log n})$ suffices for relative error $O(1/n)$.
Section~\ref{sec:flag} proves this estimate. Section~\ref{sec:sharp}
shows that the range is best possible over systems of any fixed
$r\ge2$ and $d\ge1$. Individual systems can do better.

\subsection*{Mixed dimensions and the field of definition}
Reorder the columns and change the output basis to write $\pi=[I_r\mid C_\pi]$.
Let $D\subset F$ be the $k$-span of the maximal minors of this matrix.
It contains $1$ and all the entries, by completing one column with
identity columns. Products of spaces denote the $k$-span of products. Set
$D^0=R_0=k$ and put
\begin{equation}\label{eq:mixeddef}
 h(j)=\dim_k D^j,\qquad G(u,j)=r^{-u}\dim_k(D^j R_u).
\end{equation}
A column permutation reindexes the input words. In the original column
order, changing pivots changes only the output frame. The quotient
point, its closure $Y$ and the restricted tautological quotient are
unchanged. The frame change $U_0$ sends $D$ to $(\det U_0)D$ and
$R_u$ to $U_0^{\otimes u}R_u$. Thus $h,G$ and all $w_i$ are
independent of the pivot columns.

The entries of $C_\pi$ are signed Pl\"ucker ratios and generate
$K=k(Y)=k(D)$. All normalized tensors have coordinates in $K$,
and between pivot frames $U_0\in\operatorname{GL}_r(K)$.
The projection minimum is unchanged when $F$ is replaced by $K$.
Indeed, if $L\subset F^M$ has codimension $i$, then
$\dim_K(L\cap K^M)\le M-i$ since $K$-independent vectors in $K^M$
stay independent over $F$. Enlarge this intersection to a $K$-space
of codimension $i$ and apply \eqref{eq:w}. Conversely every such
$K$-space extends to $F$ with exactly the same intersection with $R_n$.
In particular the role of the extension is through the quotient point.

\pagebreak[3]
\begin{theorem}\label{thm:mixed}
Write $\EE$ for the tautological quotient on $Y$ and
$\LL=\det\EE=\OO_Y(1)$. The function
\[
 Q(u,j)=r^{-u}\chi(Y,\EE^{\otimes u}\otimes\LL^j)
\]
is a rational-coefficient polynomial of total degree $d$ with top part
\begin{equation}\label{eq:top}
 Q_d(U,V)=c(V+U/r)^d.
\end{equation}
In particular $Q=\Delta$ when $d=0$. There is a single integer
$j_0\ge1$ such that
\begin{equation}\label{eq:exact}
 G(u,j)=Q(u,j) \qquad (u\ge0,\ j\ge j_0).
\end{equation}
For each $(r-1)/r<\rho<1$ one has, uniformly,
\begin{equation}\label{eq:exponential}
 G(u,j)=Q(u,j)+O_\rho(\rho^u)\qquad (u,j\ge0).
\end{equation}
For each $r\ge2$ the endpoint $\rho=(r-1)/r$ fails in general.
For $d\ge1$ one has uniformly
\begin{equation}\label{eq:mixed}
 G(u,j)=c(j+u/r)^d+O((1+j+u)^{d-1}).
\end{equation}
\end{theorem}

\paragraph{Dependence of constants.}
Since both $G$ and $Q$ are independent of the pivot choice, every
threshold $j_0$ valid in \eqref{eq:exact} works for every choice.
Lemma~\ref{lem:uniform} obtains $j_0$ from finitely many Serre
vanishing thresholds, including the one for the Pl\"ucker ideal.
In the geometric proof for $r\ge2$ and $d\ge1$, a constant for \eqref{eq:mixed} comes from
these thresholds, the Euler polynomials and the estimates in
Proposition~\ref{prop:small}. Section~\ref{sec:flag} then gives $C_2$
by summing a geometric series. We give no numerical bounds in terms
of the input matrix. The separate word argument in
Appendix~\ref{sec:words} supplies no bounds on its stabilization
indices $J_*$ and $u_0$.

\subsection*{Relation to previous work}
For finite fields $F/k$ choose a $k$-basis of $R_n$ as the columns
of a generator matrix of length $N=\dim_k R_n$. It has row rank
$M$ over $F$ since $R_n$ spans $F^M$, and the columns are
$k$-independent, so the code is nondegenerate. Its associated
system is $R_n$. Thus \eqref{eq:w} gives its $i$th generalized
rank weight by \cite{Ran} and \cite[Theorem 2.20 in the preprint]{MNT}. See also \cite{JP,BFG}.
There may be dependencies over $k$ among the original tensor columns.
Product-code results for generalized Hamming weights
\cite{WY,Sch,Rand} count coordinate support. Here coefficients multiply
in a common extension and the dimensions are measured over two fields.
An algebraic extension gives $d=0$, since only finitely many entries
are involved.

The image spaces form a quotient of a degree-one generated twisted
commutative algebra. The one-variable exponential-polynomial count in
Appendix~\ref{sec:words} is a special case of
\cite[Corollary 7.2.9 in arXiv:1409.1670v3]{SSG}. Hilbert series by formal languages and
equivariant methods also appear in \cite{KLS,NR}. In characteristic
zero the rank decomposition of Sam and Snowden \cite{SSM} identifies
the leading exponential term for each fixed twist with an Euler
characteristic. Appendix~\ref{sec:prior} derives the coefficients
directly from this decomposition. See also \cite{SSH} for the general
Hilbert series theory. We claim no separate priority for this specialization.
Our focus is the minimum over all quotient
ranks, its simultaneous upper flag, and a characteristic-free proof
with a uniform twist threshold and a direct bound on the missing
sections. Ganapathy \cite{Gan} treats equivariant modules over
the polynomial ring on one copy of the standard representation
in positive characteristic.

The slope perspective on tensor powers is developed in
\cite{Chen,CP,Grieve}. For compatibility of Harder--Narasimhan
filtrations with tensor products see also \cite{Cornut}. Section~\ref{sec:examples} compares two splitting
types on a curve. The word argument works in all dimensions without a
stability hypothesis. Sections~\ref{sec:det}--\ref{sec:flag} give the
projection bounds and the geometric estimate. The proof of the sharp
exponential rate uses the weaker geometric estimate first and then
the word count in Appendix~\ref{sec:words}.

\section{Alternating tensors and the lower bound}\label{sec:det}

\subsection{Two bases from subsequences}
The ring $A=\bigoplus_{j\ge0}D^jT^j\subset F[T]$ is the homogeneous
coordinate ring of $Y$. Indeed, the kernel of the map sending each
Pl\"ucker variable to the corresponding minor times $T$ consists of
the homogeneous relations of the point over $k$ and their sums.
In particular $Y$ is integral. The Hilbert polynomial \cite[Tags 00P6 and 00K1]{Stacks} gives
\begin{equation}\label{eq:h}
 h(j)=c j^d+O((1+j)^{d-1})\quad(d\ge1).
\end{equation}
We take $\Delta$ to be $d!$ times the leading Hilbert coefficient,
and enlarge the constant in \eqref{eq:h} to include $j=0$ and the entire
finite initial range. For $d=0$ we have $h(j)=\Delta$ eventually. Since $1\in D$, the
function $h$ is nondecreasing.

For each word $w$ of length $u$ on $[r]=\{1,\dots,r\}$ choose
$a_w$ disjoint subsequences of the form $1,2,\dots,r$. Disjointness
concerns positions, so their intervals may overlap. Put
\[
 \omega=\sum_{\sigma\in S_r}\operatorname{sgn}(\sigma)
 e_{\sigma(1)}\otimes\cdots\otimes e_{\sigma(r)} .
\]
Place $\omega$ on the positions of each selected subsequence and put
the basis letter $e_{w_t}$ at each remaining position $t$.
Denote the resulting tensor by $v_w$. Use the same rule on the dual
basis to obtain a functional $f_w$.

\begin{lemma}\label{lem:bases}
The $v_w$ form a basis of $F^{r^u}$ and the $f_w$ form a basis of
its dual. For $j\ge0$,
\begin{equation}\label{eq:inclusions}
 D^{j+a_w}v_w\subseteq D^j R_u,\qquad
 f_w(D^j R_u)\subseteq D^{j+u-(r-1)a_w}.
\end{equation}
\end{lemma}

\begin{proof}
In lexicographic order the first term of $v_w$ is $w$ with coefficient
one. Indeed, at the first changed position, a permutation of an
increasing subsequence must increase the letter. Both basis assertions
follow by triangularity.

On the input side, alternating any $r$ columns of $\pi$ on one chosen
subsequence gives their determinant times $\omega$. The blocks can be
chosen independently. Using the identity columns for all other positions
and taking spans proves the first inclusion. On the output side, the
functional on a column tensor gives $a_w$ maximal minors and $u-ra_w$
single entries, multiplied together. All these factors belong to $D$.
This proves the second inclusion. Neither calculation divides by $r!$.
\end{proof}

With $w$ uniform on $[r]^u$, the two bases immediately give
\begin{equation}\label{eq:means}
 \Exp h(j+a_w)\le G(u,j)\le \Exp h(j+u-(r-1)a_w).
\end{equation}
For the lower bound the indicated scalar spaces on independent vectors
add directly. For the upper bound the functionals together are injective.
More generally, if $S_i(x)$ denotes the sum of the $i$ smallest entries
of a finite list $x$, then for $u=n$
\begin{equation}\label{eq:rankedsums}
 S_i\big((h(a_w))_w\big)\le w_i(n)\le
 S_i\big((h(n-(r-1)a_w))_w\big).
\end{equation}
Indeed, for any $P$ in \eqref{eq:w}, some $i$ of the $Pv_w$ form an
$F$-basis. The corresponding $k$-subspaces $D^{a_w}Pv_w$ therefore
have independent sum. Conversely, any $i$ of the $f_w$ give a
surjection. The two bases in the lemma need not be dual to each other.

Together with Lemma~\ref{lem:words} below, these bounds already
give the stated relative deficit and a relative excess $O(n^{-1/2})$.

The same functionals also bound the dimension lost in the kernel.
For $q=M-i$ let $T_q(x)$ denote the sum of the $q$ largest entries
of a list, with $T_0(x)=0$. Then
\begin{equation}\label{eq:dual}
 w_i(n)\ge \dim_k R_n-T_q\big((h(n-(r-1)a_w))_w\big).
\end{equation}
Indeed, for any kernel $L$ of dimension $q$ over $F$, the restrictions
of the $f_w$ span $L^*$. Choose $q$ that restrict to a basis.
They embed $R_n\cap L$ into the direct sum of the corresponding
scalar spaces in \eqref{eq:inclusions}. Now use \eqref{eq:w}.
At $q=0$ this gives equality.

\subsection{Controlling a selection of words}
Write $N_j(t)$ for the number of occurrences of $j$ in the first $t$
positions of a word $w$ and set
\[
 Z(w)=\max_{j\in[r],\,0\le t\le u}|N_j(t)-t/r|.
\]

\begin{lemma}\label{lem:words}
One may choose the subsequences so that
\begin{equation}\label{eq:chain}
 0\le u/r-a_w\le (2r-1)Z(w)+2(r-1).
\end{equation}
For $u\ge1$, any set $\mathcal I\subseteq [r]^u$ of $i\ge1$ words satisfies
\begin{equation}\label{eq:selected}
 \frac{1}{i}\sum_{w\in\mathcal I}Z(w)\le C_r\sqrt{u\log(e r^u/i)}.
\end{equation}
\end{lemma}

\begin{proof}
Put $\ell_0=\lceil 2Z(w)\rceil+1$. For each positive integer
$v\le\min_j(N_j(u)-(j-1)\ell_0)$, choose occurrence number $v+(j-1)\ell_0$
of letter $j$, for $1\le j\le r$. When this occurrence arrives, the
count of letter $j+1$, if $j<r$, is at most $v+(j-1)\ell_0+2Z(w)<v+j\ell_0$.
The selected positions thus increase, and different $v$ use disjoint
positions. Counting these choices gives \eqref{eq:chain}.

For a uniform word and a fixed letter, the centered counts are sums of
independent centered Bernoulli variables. Each increment has log moment
generating function at most $\lambda^2/8$, since its second derivative
is a tilted Bernoulli variance, at most $1/4$. For $\lambda>0$, stop
the resulting exponential supermartingale at the first crossing of $x$
or at $u$. The crossing probability is at most
$\exp(-\lambda x+u\lambda^2/8)$. Using $\lambda=4x/u$ for $x>0$,
both signs and all $r$ letters gives
\[
 \prb\{Z\ge x\}\le 2r\exp(-2x^2/u).
\]
For any $\mathcal I$ the average in \eqref{eq:selected} is bounded by
\[
 \int_0^\infty\min\{1,(2r^{u+1}/i)e^{-2x^2/u}\}\,dx
 \le x_0+\frac{u}{4x_0},\qquad
 x_0=\sqrt{\frac{u}{2}\log(2r^{u+1}/i)} .
\]
The last step bounds the tail by inserting the factor $x/x_0$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Take the choices in Lemma~\ref{lem:words}, with $u=n$.
For $d\ge1$, \eqref{eq:h} and \eqref{eq:chain} give
\[
 |h(a_w)/H_n-1|\le C(1+Z(w))/n .
\]
Indeed $0\le a_w\le n/r$ and the difference of the $d$th powers
is at most $d(n/r)^{d-1}(n/r-a_w)$, also when $a_w=0$.
For $d=0$ the error vanishes above the stabilization index of $h$.
Below that index, \eqref{eq:chain} implies $n\le C(1+Z(w))$.
The same bound follows. Apply \eqref{eq:selected} to the set of
$i$ smallest lower bounds in \eqref{eq:rankedsums}.
\end{proof}

For the upper list put $b_w=n-(r-1)a_w$. Since
$b_w-n/r=(r-1)(n/r-a_w)$ and $b_w\le n$, the same argument gives
\[
 |h(b_w)/H_n-1|\le C(1+Z(w))/n.
\]
In dimension zero use $b_w\ge n/r$. The mean of the $i$ smallest
upper entries is at most the full mean. Thus \eqref{eq:rankedsums}
and Lemma~\ref{lem:words} alone bound the relative excess by
$O(n^{-1/2})$ uniformly, alongside the stated deficit estimate.
Sections~\ref{sec:geo} and~\ref{sec:flag} improve this to $O(1/n)$
with one flag.

\begin{corollary}\label{cor:ray}
For each fixed $\lambda\ge0$ one has
\[
 \lim_{u\to\infty}u^{-d}G(u,\lfloor\lambda u\rfloor)
 =c(\lambda+1/r)^d.
\]
The limit for $\lambda=0$ also holds with any fixed twist $j$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:words}, both $a_w/u$ and
$1-(r-1)a_w/u$ tend to $1/r$ in mean. Apply \eqref{eq:h} to
\eqref{eq:means}. The normalized arguments stay bounded. In dimension
zero use eventual constancy and the fact that both arguments tend to
infinity in probability.
\end{proof}

\section{The mixed Hilbert polynomial}\label{sec:geo}

The generic fibre of the tautological quotient
$k^m\otimes\OO_Y\twoheadrightarrow\EE$ over $K=k(D)$ has matrix $[I_r\mid C_\pi]$ in
the frame of the pivot columns, by the affine chart of the Grassmannian.
Its standard generating sections evaluate to precisely those columns.
Base change from $K$ to $F$ recovers $\pi$. Evaluation at this point is injective on global sections of
a vector bundle, since $Y$ is integral. Under the chosen normalization
the exterior products of the column sections of $\EE$ give exactly $D$
in the generic fibre of $\LL$. We thus view $D^jR_u$ as a subspace
of $H^0(Y,\EE^{\otimes u}\otimes\LL^j)$.

\subsection{A uniform twist}
The following elementary vanishing statement is useful for both $\EE$
and a quotient of $\EE^{\otimes r}$. For a coherent sheaf $\FF$ write
$\FF(j)=\FF\otimes\LL^j$.

\begin{lemma}\label{lem:uniform}
Let $\mathcal A_1,\ldots,\mathcal A_l$ be a finite list of vector bundles
on $Y$ with given finite-dimensional spaces $V_i$ and surjections
$V_i\otimes\OO_Y\twoheadrightarrow\mathcal A_i$.
There exists $J_{\rm gen}$ independent of the length and entries of a word
$i_1,\dots,i_v$ such that for $j\ge J_{\rm gen}$ the bundle
$\mathcal A=(\mathcal A_{i_1}\otimes\cdots\otimes\mathcal A_{i_v})$
satisfies
\[
 H^\gamma(Y,\mathcal A(j))=0\quad(\gamma>0),\qquad
 D^j\otimes_k V_{i_1}\otimes_k\cdots\otimes_k V_{i_v}
 \twoheadrightarrow H^0(Y,\mathcal A(j)).
\]
The empty word is allowed.
\end{lemma}
\begin{proof}
For $j$ sufficiently large $D^j=H^0(Y,\LL^j)$, by Serre vanishing
for the ideal sheaf of the Pl\"ucker embedding \cite[Tag 0B5U]{Stacks}. Write $\mathcal K_i$
for the kernel of the indicated evaluation. Tensor the two-term
resolutions $[\mathcal K_i\to V_i\otimes\OO_Y]$ in degrees $-1,0$
and twist by $\LL^j$. The resulting complex resolves $\mathcal A(j)$
because the resolutions split locally.

Write $\mathcal K^\bullet$ for this complex. The terms
$E_1^{-a,\gamma}=H^\gamma(Y,\mathcal K^{-a})$ for $\gamma\ge a$ vanish except possibly
$E_1^{0,0}$. Indeed, for $0\le a\le d$ the terms of $\mathcal K^{-a}$ are
direct sums of twists of products of $a$ kernel bundles. There are
only finitely many such types, so one twist threshold kills all
positive cohomology by Serre vanishing \cite[Tag 0B5U]{Stacks}.
For $a>d$ use vanishing above the dimension
\cite[Tag 02UZ]{Stacks}. The spectral sequence converges
to $H^{\gamma-a}(Y,\mathcal A(j))$. No differential can leave $(0,0)$
since all positive columns are zero. Thus $H^0$ is a quotient of the
corner by incoming differentials and the edge map is the stated
multiplication map, using the equality for $D^j$ established first.
There is no positive cohomology.
\end{proof}

\begin{lemma}\label{lem:euler}
The function $r^{-u}\chi(Y,\EE^{\otimes u}(j))$ on nonnegative pairs
is a polynomial in $u,j$ of total degree at most $d$.
\end{lemma}
\begin{proof}
Filter $G_0(Y)\otimes\mathbb Q$ by the images of $K_0(\mathcal C_l)
\otimes\mathbb Q$, where $\mathcal C_l$ consists of coherent sheaves
supported in dimension at most $l$. Modulo the preceding step the
image factors through $K_0(\mathcal C_l/\mathcal C_{l-1})$ by
the exact sequence
\[
 K_0(\mathcal C_{l-1})\longrightarrow K_0(\mathcal C_l)
 \longrightarrow K_0(\mathcal C_l/\mathcal C_{l-1})\longrightarrow0 .
\]
A coherent sheaf has a filtration by ideal sheaves on integral
subschemes, pushed forward to $Y$ \cite[Tags 02S9 and 01YF]{Stacks}.
On such a subscheme $Z$, every nonzero ideal has quotient in
$\OO_Z$ of smaller support. Hence the classes $[\OO_Z]$ generate
the graded piece. A rank-$a$ bundle is trivial on a dense open of
each $Z$, so its restriction agrees with $\OO_Z^a$ in the quotient
category (intersect the two lattices in the common generic fibre).
Tensoring by it minus $a$ times the identity thus lowers the filtration.
Let $T_{\EE}$ and $T_{\LL}$ be the commuting operators given by tensoring with
$\EE$ and $\LL$, respectively, and write $I$ for the identity.
Expanding both powers gives
\[
 r^{-u}\chi(Y,\EE^{\otimes u}(j))=
 \sum_{\substack{a,b\ge0\\a+b\le d}}\binom ua\binom jb
 \chi\big((T_{\EE}/r-I)^a(T_{\LL}-I)^b[\OO_Y]\big).
\]
Here $\chi$ on the right denotes the additive Euler characteristic.
\end{proof}

Denote this polynomial by $Q$. Lemma~\ref{lem:uniform} applied to
$\EE$ proves \eqref{eq:exact} for sufficiently large $j$. For every
$\lambda>0$, apply Corollary~\ref{cor:ray} to $j=\lfloor\lambda u\rfloor$.
It follows that $Q_d(1,\lambda)=c(\lambda+1/r)^d$, which identifies
the entire homogeneous part and proves \eqref{eq:top}.

\subsection{Small twists and the determinant line}
We next compare the actual tensor image with the Euler characteristic
when $j$ stays bounded. For $r=1$ the equality $G(u,j)=h(u+j)$
settles this case by eventual polynomiality. Assume $r\ge2$ and set
\[
 \mathcal W=\EE^{\otimes r},\qquad B_0=r^r,\qquad
 0\longrightarrow\LL\longrightarrow\mathcal W
   \longrightarrow\UU\longrightarrow0 .
\]
The first map sends a wedge to the alternating tensor of its factors.
In a local frame a coefficient of its generator is 1. It is therefore
a subbundle inclusion in every characteristic, and $\UU$ is a bundle
of rank $B_0-1$. No splitting by a normalized antisymmetrizer is used.

We use $\UU$ with the generating space $(k^m)^{\otimes r}$
inherited from $\mathcal W$. Fix $j_0\ge1$ large enough for
Lemma~\ref{lem:uniform} with $\EE$ and $\UU$ together. In particular
\eqref{eq:exact} holds for this choice.

\begin{proposition}\label{prop:small}
Assume $r\ge2$. Write $u=rp+s$, where $0\le s<r$.
For $0\le j<j_0$ and $N=\dim_k(D^jR_u)$,
$\mathcal V=\EE^{\otimes u}(j)$, one has
\[
 \max\big\{|N-\chi(Y,\mathcal V)|,\, h^0(Y,\mathcal V)-N\big\}
 \le C(1+p)^{d+j_0-1}(B_0-1)^p .
\]
\end{proposition}
\begin{proof}
Filter $\mathcal W^{\otimes p}\otimes\EE^{\otimes s}(j)$ by the
subbundles $\FF^a$ generated by putting $\LL$ in at least $a$ of the
$p$ block positions. Thus $\FF^0=\EE^{\otimes u}(j)$ and
$\FF^{p+1}=0$. Locally split $\mathcal W$ as $\LL\oplus\UU$. In the
expanded tensor product these are partial direct sums, hence subbundles.
The canonical quotients are
\begin{equation}\label{eq:graded}
 \FF^a/\FF^{a+1}\simeq
 \bigoplus_{\substack{I\subseteq[p]\\ |I|=a}}
     (\UU^{\otimes(p-a)}\otimes\EE^{\otimes s})(j+a).
\end{equation}
For the inverse map put $\LL$ in the slots of $I$ and lift the
other $\UU$ factors locally to $\mathcal W$. Changing a lift introduces
an extra $\LL$ and vanishes modulo $\FF^{a+1}$. This defines a global
map, an isomorphism by the local direct sum description.
Set $\beta=\min(p+1,j_0-j)$.

For $a\ge\beta$ each summand in \eqref{eq:graded} has zero higher
cohomology. Every section of it lifts to a section in $D^jR_u$
lying in $H^0(Y,\FF^a)$. Indeed, by Lemma~\ref{lem:uniform} the
sections are generated by $D^{j+a}$ and the prescribed generators
of the displayed tensor factors. Write $D^{j+a}=D^jD^a$.
Realize the $a$ factors of $D$ by alternating input columns in the
blocks of $I$, and use ordinary column tensors in the other blocks.
The lift lies in $\FF^a$ because the alternating factors land
in the line subbundles. Its class has only the $I$ component, since
for any other subset of size $a$ some $\LL$ factor maps to $\UU$
and hence to zero. Subtract such lifts from a section of $\FF^a$
to obtain a section of $\FF^{a+1}$. Descending from $\FF^{p+1}=0$
and using the long cohomology sequences for higher degrees yields
\begin{equation}\label{eq:good}
 H^0(Y,\FF^\beta)\subseteq D^jR_u\subseteq H^0(Y,\FF^0),
 \qquad H^\gamma(Y,\FF^\beta)=0\quad(\gamma>0).
\end{equation}

For $\beta=p+1$ the leftmost space is zero and the induction is empty.

For $a<\beta$ write $\mathcal P_{a,s}$ for one summand in
\eqref{eq:graded}. Uniformly in the bounded indices $a,j,s$, we claim
\[
 |\chi(Y,\mathcal P_{a,s})|+h^0(Y,\mathcal P_{a,s})
 \le C(1+p)^d (B_0-1)^{p-a},
\]
where $h^0$ denotes dimension over $k$. For the Euler characteristic
use the filtration argument of Lemma~\ref{lem:euler} with $\UU$
in place of $\EE$ and starting class $[\EE^{\otimes s}(j+a)]$.
For the section bound multiply by the $j_0$th power of the pivot
minor. This section of $\LL^{j_0}$ has generic value $1$ in the
pivot frame. Multiplication is injective since $\mathcal P_{a,s}$ is
locally free and $Y$ is integral. After this additional twist
the higher cohomology vanishes, so the same Euler estimate applies.
There are only finitely many starting classes, as $a,j<j_0$ and $s<r$.
Take the maximum of their constants.

By \eqref{eq:good}, both $N$ and $h^0(Y,\FF^0)$ are at least
$\chi(Y,\FF^\beta)$ and exceed it by at most the sum of the $h^0$ of the
remaining graded pieces. Likewise $\chi(Y,\FF^0)-\chi(Y,\FF^\beta)$ is the sum of the
Euler characteristics of the pieces with $a<\beta$. Summing the preceding bounds
with multiplicities $\binom pa$ for $a<\beta\le j_0$ gives the result.
\end{proof}

After division by $r^u=B_0^p r^s$, the proposition gives
\begin{equation}\label{eq:coarse}
 G(u,j)-Q(u,j)=O_\eta(\eta^u),\qquad (1-r^{-r})^{1/r}<\eta<1
\end{equation}
uniformly for $r\ge2$, including large twists by \eqref{eq:exact}.
This already proves \eqref{eq:mixed} by \eqref{eq:top}, with $r=1$
following from \eqref{eq:h}. Corollary~\ref{cor:bases} will sharpen
\eqref{eq:coarse} to \eqref{eq:exponential}.

\section{One flag for all projection ranks}\label{sec:flag}

A determinant contraction reduces output rank by a factor of $r^r$
while retaining the same leading term per remaining coordinate. The
ranks between these powers require a choice of order.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
When $r=1$ the result is \eqref{eq:h} or eventual constancy. For $d=0$
we have $R_n\subseteq(D^n)^M$ and $h(n)\le\Delta$, so the standard
coordinate flag suffices. Suppose $r\ge2$ and $d\ge1$.

Write $n=pr+s$ with $0\le s<r$. On each block of $r$ sites take
a basis of the dual space whose first member is the determinant
functional. For example, replace the coordinate functional indexed by
$(1,\dots,r)$ by the determinant, put it first and keep all other
coordinate rows in lexicographic order. On the last $s$ sites use
the lexicographically ordered coordinate rows, omitting this
block if $s=0$. Order the tensor products of these rows lexicographically.
This order is fixed before choosing $i$.

Let $P_i$ consist of the first $i$ rows. Choose $\tau$ maximal in
$\{0,\ldots,p\}$ such that $i\le r^{n-r\tau}$ and put $u=n-r\tau$.
Then
\[
 i\le r^u<r^r i .
\]
All the selected rows begin with $\tau$ determinant contractions.
Those contractions send $R_n$ onto $D^\tau R_u$. In the remaining row
order, partition the first $i$ rows into maximal complete prefix sets.
Such a set fixes some initial block choices and allows all choices
afterwards. If all rows remain, use the empty prefix.

For a prefix occupying $\ell$ sites there are $r^{u-\ell}$ rows in
its set. A coordinate block of length $v$ contributes a product
of $v$ entries. A determinant block contributes a minor in $D$, hence
in $D^r$ since $1\in D$. The prefix product therefore lies in $D^\ell$,
including when it ends with the short block. Hence the image
on that set is contained, up to an invertible change of the remaining
output basis, in $D^{\tau+\ell}R_{u-\ell}$. By \eqref{eq:mixed} its
dimension per row is at most
\begin{align*}
 G(u-\ell,\tau+\ell)
 &\le c\left(n/r+(1-1/r)\ell\right)^d+O((1+n)^{d-1})\\
 &\le H_n+C(1+\ell)n^{d-1}.
\end{align*}

At any positive depth $\nu$ in blocks, at most $B_0-1$ maximal complete
prefixes occur, with $B_0=r^r$. Indeed, the children of
each node are consecutive intervals of leaves, of equal size, in
a tree with branching $r^r$ for full blocks and $r^s$ for a last
short block. At each depth at most one interval straddles the cut
after leaf $i$. Only its children can be maximal complete intervals
at the next depth. At least one child is incomplete or unselected.
If the root is complete it alone is used. A prefix
at depth $\nu$ has $r(\nu-1)<\ell\le r\nu$, allowing for the short last
block. Its row count is at most $r^u B_0^{-(\nu-1)}$. Thus
\[
 \frac1i\sum_{\text{prefixes}}\ell\,r^{u-\ell}
 \le B_0(B_0-1)r\sum_{\nu\ge1} \nu B_0^{-(\nu-1)}.
\]
Dimension is subadditive over disjoint groups of output coordinates.
Averaging the per-row estimate proves
$\dim_k P_i R_n\le i(H_n+C'n^{d-1})$, as desired.
\end{proof}

\begin{remark}
The flag uses $k$-valued rows in the normalized output basis. Undoing
the normalization gives an $F$-valued flag for the original matrix.
The lower bound has allowed all $F$-linear surjections from the outset.
\end{remark}

\subsection*{The complementary estimate}
For $q=M-i>0$, apply \eqref{eq:selected} to the $q$ largest upper
entries in \eqref{eq:dual}. The estimate for $h(b_w)$ in
Section~\ref{sec:det} gives
\[
 T_q((h(b_w))_w)\le qH_n\left(1+C\sqrt{\frac{\log(eM/q)}n}\right).
\]
By \eqref{eq:mixed} at $(n,0)$ we have
$\dim_k R_n=MH_n(1+O(1/n))$ for $d\ge1$. For $d=0$ we have
$Q=H_n=\Delta$. If $r\ge2$, \eqref{eq:coarse} gives
$G(n,0)=\Delta+O_\eta(\eta^n)$. If $r=1$, then $G(n,0)=h(n)$
is eventually $\Delta$. This proves the same dimension estimate
in dimension zero. Consequently
\begin{equation}\label{eq:near}
 \frac{w_i(n)}{iH_n}\ge
 1-C\frac{M}{i}\left(\frac1n+\frac{B(q/M)}{\sqrt n}\right).
\end{equation}
The same inequality holds at $q=0$ by the full dimension estimate.
Combining it with the flag bound proves the assertion of
Section~\ref{sec:intro} for $i\ge M/2$.

The function $B$ is increasing on $[0,1]$. For $n\ge3$ put
$x_n=(n\log n)^{-1/2}$. Then $B(x_n)\sim 1/\sqrt{2n}$.
If $x=O(x_n)$, monotonicity gives $B(x)=O(n^{-1/2})$.
Conversely, if $B(x)=O(n^{-1/2})$, first use $x\le B(x)$, so
$\log(e/x)\ge \tfrac12\log n-O(1)$ for $x>0$. Substitution gives
$x=O(x_n)$. This explains the logarithm in the range near full rank.

\section{Sharpness and examples}\label{sec:sharp}\label{sec:examples}

\subsection{Sharp orders in each positive dimension}
For any $d\ge1$ take $F=k(x_1,\ldots,x_d)$ with the $x_l$
algebraically independent, and set
\[
 \pi=[e_1,e_2,x_1e_1,\ldots,x_de_1].
\]
Here $Y$ is a linearly embedded $\mathbf P^d$, $M=2^n$ and
$H_n=(n/2)^d/d!$. On an output word with $j$ occurrences of the letter $1$ the
coefficient space consists of all polynomials of total degree at most
$j$. Each monomial occurs on that coordinate alone. Thus the sum is
direct. For any projection, choose $i$ coordinate vectors with
independent images. The resulting lower bound is attained by keeping
the $i$ cheapest coordinates. Hence $w_i(n)$ sums the $i$ smallest
entries of
\begin{equation}\label{eq:split}
 \left\{ h_d(j)=\binom{j+d}{d}\ \text{with multiplicity }\binom nj
 \ :\ 0\le j\le n\right\}.
\end{equation}

\pagebreak[3]
\begin{theorem}\label{thm:sharp}
For this system,
\[
 \frac{w_M(n)}{MH_n}=1+\frac{d(3d+1)}{2n}+O_d(n^{-2}).
\]
Put $C_d=\prod_{l=1}^d(1+2l)-1$. Uniformly for $1\le i\le M/2$
and $n\ge\max(64,12 C_d^2)$,
\[
 1-\frac{w_i(n)}{iH_n}\asymp_d \sqrt{\frac{\log(eM/i)}{n}} .
\]
\end{theorem}

\begin{proof}
Write $J\sim\bin(n,1/2)$ and $\mu=n/2$. The full average is
$\Exp h_d(J)$. Expand $\prod_{l=1}^d(J+l)$ about $\mu$.
The linear term in $J-\mu$ averages to zero and the second moment
is $n/4$. Odd centered moments vanish and centered moments of order
$2a$ are $O_a(n^a)$ by independence, since every trial in a
nonzero term occurs at least twice. Dividing by $\mu^d$, the two
first-order contributions are $\binom d2/n$ and $d(d+1)/n$.

For the lower half of \eqref{eq:split} we have $j\le\mu$ and
\[
 h_d(j)/H_n=\prod_{l=1}^d(j/\mu+2l/n)
 \le (j/\mu)^d+C_d/n\le j/\mu+C_d/n.
\]
The mean of $1-j/\mu$ on the bottom half is $\Exp|J-\mu|/\mu$,
including ties. It is at least $1/\sqrt{3n}$ by H\"older's inequality
and $\Exp(J-\mu)^4\le3(n/4)^2$. The mean can only increase for
a shorter initial segment, so $C_d/n$ absorbs at most half of it.
This proves the required lower estimate for
$\lambda_i=\log(M/i)<2\log(1/c_0)$ with the absolute $c_0$ below, since
$\sqrt{1+\lambda_i}$ is bounded in that range.

For $0\le v\le n/8$ and $n\ge64$ we have
\begin{equation}\label{eq:tail}
 \prb\{J\le\mu-v\}\ge c_0\exp(-6v^2/n),\qquad c_0=e^{-6}/4 .
\end{equation}
There are at least $\sqrt n/2$ integers in $[\mu-v-\sqrt n,\mu-v]$,
all in $[n/4,3n/4]$. Stirling's two-sided bounds
$\sqrt{2\pi l}(l/e)^l\le l!\le e\sqrt l(l/e)^l$ for $l\ge1$ give
each mass at least $(2\sqrt n)^{-1}\exp(-3(j-\mu)^2/n)$, since
the binary relative entropy from $1/2$ has second derivative at most
$16/3$ on $[1/4,3/4]$. Use $(v+\sqrt n)^2\le2v^2+2n$.

Set $v=\sqrt{n\lambda_i}/8\le n/8$.
If $\lambda_i\ge2\log(1/c_0)$ then \eqref{eq:tail} is at least
$c_0 e^{-\lambda_i/2}\ge i/M$. All selected $j$ are then at most $\mu-v$,
and $v\ge C_d\sqrt{24\log(1/c_0)}/8>C_d$ by $n\ge12C_d^2$.
Thus the relative deficit is at least $v/\mu-C_d/n\ge v/(2\mu)$.
The reverse bound
follows from Theorem~\ref{thm:main}.
\end{proof}

For $d=1$ the full ratio is exactly $1+2/n$. The half-rank
deficit is positive precisely for $n\ge7$. Indeed the bottom average
is $1+\mu-\Exp|J-\mu|$. The expectation for $n=2s$ is
$s\binom{2s}{s}/4^s$ by telescoping, with the same value at $2s-1$
by conditioning on the last trial. This is increasing in $s$ and
first exceeds $1$ at $s=4$. Here $w_1(n)=1$ while the single row
with entries $x_1^{(n+1)j}$, $0\le j<M$, is injective on $R_n$
by disjoint degree intervals.

\paragraph{Reflection at rank two.}
For $d=1$ replacing a word by its letterwise complement pairs the
costs $j+1$ and $n-j+1$. Hence for $1\le q\le M/2$,
\[
 w_{M-q}(n)=(M-2q)(n/2+1)+w_q(n).
\]
Writing $\epsilon_i=1-w_i(n)/(iH_n)$ gives
$\epsilon_{M-q}=(q\epsilon_q-2(M-2q)/n)/(M-q)$.
Theorem~\ref{thm:sharp} therefore gives the converse to the
$O(1/n)$ range in \eqref{eq:near} for this example.

\paragraph{The lower bound for arbitrary output rank.}
For fixed $r\ge2$, $d\ge1$ add $r-2$ trivial directions to the
split example, giving $[I_r\mid x_1e_1,\ldots,x_de_1]$.
The minors again span $1,x_1,\ldots,x_d$. The costs are $h_d(j)$
with multiplicity $\binom nj(r-1)^{n-j}$, by the same direct-sum
argument. Thus $J\sim\bin(n,\vartheta)$ with $\vartheta=1/r$, $\mu=n\vartheta$ and
$H_n=\mu^d/d!$. For this system again set $\epsilon_i=1-w_i(n)/(iH_n)$.
We claim that for all sufficiently large $n$,
\begin{align}
 \epsilon_i &\asymp_{r,d}\sqrt{\log(eM/i)/n}
                    &&(1\le i\le M/2),\label{eq:lowall}\\
 \epsilon_{M-q}&\ge c_{r,d}\, B(q/M)/\sqrt n-C_{r,d}/n
                    &&(0\le q\le M/2),\label{eq:highall}
\end{align}
where $c_{r,d}>0$. In particular, for any sequence $i\ge M/2$
this system has $|\epsilon_i|=O(1/n)$ exactly when
$M-i=O(M/\sqrt{n\log n})$, by \eqref{eq:near} and the inversion
of $B$ in Section~\ref{sec:flag}.

Put $X=J-\mu$. For each fixed $r\ge2$ and all sufficiently large $n$,
the averages of
$X$ on the largest $t$ entries and of $-X$ on the smallest $t$
entries of $J$ are each at least
\[
 c_r\sqrt{n\log(eM/t)},\qquad 1\le t\le M/2.
\]
For the half sample maximize over weights in $[0,1]$ of mean
$1/2$. Moving weight to larger values selects the top half,
with a fractional last entry if $M$ is odd. For either
$U=X$ or $U=-X$, give each word weight
$(1+\mathbf1_{\{U>0\}}-\prb(U>0))/2$. These weights lie in $[0,1]$
and have mean $1/2$. Their weighted average of $U$ is
$\Exp |X|/2$. The best half therefore does at least this well,
and the average over the largest $t$ increases weakly as $t$ decreases.
Since $\Exp X^2=n\vartheta(1-\vartheta)$ and $\Exp X^4=O_r(n^2)$, H\"older gives
$\Exp|X|\gg_r\sqrt n$. This suffices for bounded $\log(M/t)$.

For the remaining fractions set $\lambda_t=\log(M/t)$, $v=\alpha\sqrt{n\lambda_t}$. Choose
$\alpha>0$ small in terms of $\vartheta$. Since $\lambda_t\le n\log r$, both
intervals $\mu\pm[v,v+\sqrt n]$ lie in
$[n\vartheta/2,n(1+\vartheta)/2]$ for large $n$. On this compact range of proportions
Stirling's bounds give each mass at least
$c_r n^{-1/2}\exp(-C_r(j-\mu)^2/n)$, by the bounded second
derivative of relative entropy from $\vartheta$. Summing over each interval
gives at least $c'_r\exp(-C'_r\alpha^2\lambda_t)$, with constants independent
of $\alpha$. Take $C'_r\alpha^2\le1/2$. For $\lambda_t$ above a fixed constant
this is at least $e^{-\lambda_t}=t/M$. Both selected tails then have
deviation at least $v$ throughout.

For $0\le j\le n$ we have, uniformly,
\[
 1+d(j-\mu)/\mu\le h_d(j)/H_n
 \le 1+d(j-\mu)/\mu+C_{r,d}\big(1/n+(j-\mu)^2/n^2\big).
\]
Indeed the product differs from $(j/\mu)^d$ by a nonnegative
$O_{r,d}(1/n)$, and we use convexity and Taylor's formula on $[0,r]$.
Now take $t=i$. For $\lambda_i=\log(M/i)$ below the fixed cutoff,
the mean quadratic remainder on the bottom
$i$ is $O_{r,d}(1/n)$ by the full second
moment. The lower-tail average just proved now gives the required
deficit. For larger $\lambda_i$ all selected $j$ are at most $\mu-v$,
so $h_d(j)/H_n\le j/\mu+O_{r,d}(1/n)$. This proves the lower
estimate in \eqref{eq:lowall}, and \eqref{eq:main} gives the reverse.
For \eqref{eq:highall}, the full mean cost divided by $H_n$ is
$1+O_{r,d}(1/n)$ by the same expansion. The largest $q>0$ costs
have normalized mean at least $1+c_r\sqrt{\log(eM/q)/n}$ by the
tangent inequality. Subtract their sum from the total and divide
by $M-q\ge M/2$. This gives
$\epsilon_{M-q}\ge c_r q\sqrt{\log(eM/q)/n}/(M-q)-O_{r,d}(1/n)$.
The case $q=0$ follows directly from the full mean.

\paragraph{Sharp excess at every rank.}
For any $r\ge1$ and $d\ge1$ use the same field and take
$\pi=[I_r\mid x_1 I_r\mid\cdots\mid x_d I_r]$.
Its maximal minors span all monomials of degree at most $r$,
since one can choose a scalar multiple of each basis vector
independently. Thus $h(j)=\binom{rj+d}{d}$, $\Delta=r^d$ and
$H_n=n^d/d!$. Every output coordinate carries an independent copy
of the entire polynomial space of degree at most $n$. By selecting
$i$ independent projected basis vectors for the lower bound and
using a coordinate projection for equality, we get simultaneously
\begin{equation}\label{eq:balanced}
 w_i(n)=i\binom{n+d}{d},\qquad
 \frac{w_i(n)}{iH_n}=\prod_{\ell=1}^d(1+\ell/n)
 =1+\frac{d(d+1)}{2n}+O_d(n^{-2}).
\end{equation}
Thus the upper order in Theorem~\ref{thm:main} is necessary even
when the rank is prescribed in advance.

\subsection{A smooth conic and the endpoint rate}
\begin{proposition}\label{prop:conic}
For $\pi=[e_1,e_2,(t,t^2)^{\mathrm t}]$ over $k(t)$, in every
characteristic,
\[
 \dim_k D^jR_u=2^u(2j+u+1)-\mathbf1_{\{j=0\}}\binom{u+1}2 .
\]
Consequently $i(n+1)-\binom{n+1}2\le w_i(n)\le i(n+1)$.
\end{proposition}
\begin{proof}
The kernel line parametrizes a smooth conic. On $\mathbf P^1$ with
coordinates $[S:T]$, a constant change of input coordinates gives the
presentation
\[
 \OO^3\twoheadrightarrow \OO(1)^2,\qquad
 (S,0),\ (T,S),\ (0,T).
\]
Indeed its kernel is generated locally by the homogeneous triple
$(T^2,-ST,S^2)$ in the appropriate trivialization, a signed permutation
of the original kernel coordinates after homogenization. The minors
span all quadrics, so $D^j=H^0(\OO(2j))$ in the corresponding frame.
For $j\ge1$ the resolution in Lemma~\ref{lem:uniform} gives all
sections, since the sole kernel is $\OO(-2)$ and
$H^1(\OO(2j-2))=0$.

Write $V=k^2$. At twist zero project
$H^0(\OO(u))\otimes V^{\otimes u}$ onto
$H^0(\OO(u))\otimes\operatorname{Sym}^u V$.
The kernel is spanned by adjacent differences, with an alternating
pair $e_1\otimes e_2-e_2\otimes e_1$ in the two positions. For $u\ge2$
each such subspace lies in $R_u$, since alternating those columns
gives $D$ and the other positions give $R_{u-2}$. Their product is
$DR_{u-2}$, the full space by the case $j=1$. For $u<2$ the kernel is zero.

The symmetric image is the degree-$u$ span of the three forms
$SX,TX+SY,TY$ in two further variables $X,Y$. These forms are
algebraically independent. Set $S=1$ and observe that $T$ satisfies
$X Z^2-(TX+Y)Z+TY=0$ at $Z=T$. Hence $k(T,X,Y)$ is algebraic over
the field generated by the three specialized forms. The image has
dimension $\binom{u+2}2$ in a target of dimension $(u+1)^2$. The
difference is $\binom{u+1}2$ as claimed. This argument uses no
division by a factorial in $k$.

For $u=n$ the full section space consists of $2^n$ independent copies
of the same polynomial space of dimension $n+1$. Under any rank-$i$
map, $i$ coordinate vectors have independent images. Coordinate
projection attains this lower bound for full sections. Restricting to
$R_n$ loses at most its codimension, giving both inequalities.
\end{proof}

Here $H_n=n$. At every rank $i\ge\binom{n+1}2$ there is no positive
relative deficit. More precisely the ratio is at least
$1+1/n-(n+1)/(2i)$, hence at least $1+1/(2n)$ for
$i\ge n(n+1)$. This balanced bundle has a different behavior
from $\OO(1)\oplus\OO$ on the line in Theorem~\ref{thm:sharp}.

\begin{corollary}\label{cor:endpoint}
For every $r\ge2$ the system $[I_r\mid(t,t^2,0,\ldots,0)^{\mathrm t}]$
satisfies
\[
 G(u,j)-Q(u,j)=
 -\mathbf1_{\{j=0\}}\left(\frac{r-1}{r}\right)^u
 \left(\frac{u}{r-1}+\frac{u(u-1)}{2(r-1)^2}\right).
\]
\end{corollary}
\begin{proof}
The quotient is the direct sum of the conic bundle and $r-2$
trivial lines, with generators supported separately. Decompose by
the subset of positions using the first summand. For $l$ such
positions there are $\binom ul(r-2)^{u-l}$ copies of the conic
system at length $l$ (use $0^0=1$). Each contributes the deficiency
of Proposition~\ref{prop:conic} at twist zero and zero otherwise.
Higher cohomology vanishes. Summing by the binomial theorem gives
the formula.
\end{proof}

For $r>2$, adding these trivial summands does not preserve the
conic's excess at all large ranks. The $(r-2)^n$ coordinates with
only trivial factors have cost one each, whereas $H_n=2n/r$.
At full rank the normalized excess is still asymptotic to $r/(2n)$,
by the corollary and $Q(n,0)=1+2n/r$.

\subsection{A correction of opposite sign}\label{sec:cusp}
Let $t$ be transcendental over $k$. For $[e_1,e_2,t e_1,t^3 e_1]$ the Pl\"ucker image is a
plane cubic with parametrization $[1:t:t^3]$. Its homogeneous ideal
in its linear span is generated by $X_1^3-X_0^2X_2$. Thus
$h(0)=1$ and $h(j)=3j$ for $j\ge1$. The same direct sum argument
now gives
\[
 G(u,j)=2^{-u}\sum_{\ell=0}^u\binom u\ell h(j+\ell)
 =3(j+u/2)+2^{-u}\mathbf1_{\{j=0\}}.
\]
In particular $G(u,0)$ never equals $Q(u,0)$, however large $u$
becomes. A zero threshold in \eqref{eq:exact} cannot be imposed in
general.

\subsection{A slope comparison on curves}\label{sec:curve}
Let $B_n=\EE^{\otimes n}$ and let $m_i(n)$ be the minimum in
\eqref{eq:w} with $H^0(Y,B_n)$ in place of $R_n$, evaluated at
the generic point. For $\delta_n=h^0(Y,B_n)-\dim_kR_n$ we have
\begin{equation}\label{eq:loss}
 m_i(n)-\delta_n\le w_i(n)\le m_i(n).
\end{equation}
Indeed the loss for each map lies in $[0,\delta_n]$, since the
quotient of its two images is a quotient of $H^0(Y,B_n)/R_n$.

Now suppose $Y$ is a curve and $r\ge2$. Let $\nu:X\to Y$ be its
normalization. Write $m_i^Y(n)=m_i(n)$ and define $m_i^X(n)$ using
$H^0(X,\nu^*B_n)$ in the same generic fibre. Inclusion and pullback give
\[
 w_i(n)\ \le\ m_i^Y(n)\ \le\ m_i^X(n).
\]
The first comparison measures the effect of using only the given
generators on $Y$. The second measures the effect of passing to $X$.
We compare minima, allowing the optimizing map to vary. For example,
in Section~\ref{sec:cusp} at $n=i=1$, the first coordinate has dimension
$3$ on $Y$ and $4$ on $X$. The second coordinate realizes both
minima, each equal to $1$.

\pagebreak[3]
\paragraph{Exact loss for the cuspidal cubic.}
For the example of Section~\ref{sec:cusp}, over any field,
\[
 \delta_n=0,\qquad m_i^X(n)-m_i^Y(n)=i-1
 \qquad(n\ge1,\ 1\le i\le 2^n).
\]
Indeed, after reordering the inputs the quotient is the direct sum
of $(1,t,t^3)$ and $(1)$. Restricting the plane's universal quotient
line and adjoining the constant summand gives
$\EE\simeq\OO_Y(1)\oplus\OO_Y$. The map
$[S:T]\mapsto[S^3:S^2T:T^3]$ is an isomorphism on $S\ne0$.
On $T\ne0$ put $z=S/T$, $u=X_0/X_2$ and $v=X_1/X_2$. The chart map is
\[
 k[u,v]/(v^3-u^2)\ \xrightarrow{\;\sim\;}\ k[z^2,z^3]\ \subset\ k[z],
 \qquad (u,v)\longmapsto(z^3,z^2).
\]
The inclusion is finite since $1,z$ generate $k[z]$ as a module. Thus
$X=\mathbf P^1$ and $\nu^*\OO_Y(1)=\OO_{\mathbf P^1}(3)$.
Each word with $\ell$ occurrences of $e_1$ contributes one copy
of $\OO_Y(\ell)$ to $B_n$. The plane cubic sequence
\[
 0\longrightarrow\OO_{\mathbf P^2}(\ell-3)
 \longrightarrow\OO_{\mathbf P^2}(\ell)
 \longrightarrow\OO_Y(\ell)\longrightarrow0
\]
and $H^1(\mathbf P^2,\OO(\ell-3))=0$ \cite[Tag 01XS]{Stacks}
show that products of the three plane coordinates span all sections
on this summand, including $H^0(Y,\OO_Y)=k=D^0$ for $\ell=0$.
The columns realize these products on each word
separately. Hence $R_n=H^0(Y,B_n)$ in the generic fibre.

The dimensions per word on $Y$ and $X$ are respectively
$h(\ell)$ and $3\ell+1$, each with multiplicity $\binom n\ell$.
For either list, any rank-$i$ map sends some $i$ coordinate vectors
to independent vectors over $F$ (or over $K$ by Section~1). Their coefficient
spaces therefore contribute a direct sum over $k$. Projection onto
the $i$ cheapest coordinates attains the resulting lower bound.
Both lists are increasing with $\ell$. They agree on the unique
word with $\ell=0$, and for $\ell\ge1$ we have $h(\ell)=3\ell$.
Subtracting the two minimum sums proves the formula. In particular,
the full section dimensions differ by $2^n-1$.

\paragraph{Slopes over the ground field.}
Following \cite[Section~2]{Comp}, let $\widetilde C$ be the normalization of
a reduced irreducible component of $X_{\bar k}$ dominating $X$. In characteristic $p>0$
precompose with the relative Frobenius
$\widetilde C^{(-e)}\to\widetilde C$ over $\bar k$, choosing $e$ so the
pulled-back bundle has strongly semistable Harder--Narasimhan factors
\cite{Lang,RR}. By finite presentation the curve and map descend to a
finite, possibly inseparable extension $k'/k$. This gives a smooth
geometrically integral projective curve $X'$ over $k'$ and a finite
surjective $k$-morphism $f:X'\to X$. The normalized
strong slopes of $\nu^*\EE$ are the geometric Harder--Narasimhan
slopes of $f^*\nu^*\EE$ divided by
$\gamma=[k'(X'):K]/[k':k]$. Pullback multiplies degrees over $k$
by the full function field degree. Computing Euler characteristics
over $k'$ then divides them by $[k':k]$.
Write $s_1\le\cdots\le s_M$ for the ordered $n$-fold sums of the
normalized strong slopes, with multiplicities, and put $S_i=\sum_{a=1}^i s_a$.

Choose a fixed effective divisor $Z$ on $X$ with
$\nu_*\OO_X(-Z)\subseteq\OO_Y$, using the conductor.
With $V_n=\nu^*B_n$ the projection formula gives
\[
 \nu_*(V_n(-Z))\subseteq B_n\subseteq\nu_*V_n .
\]
Fix a closed point $x$ of $X$ of degree $d_x=[k(x):k]$.
By \cite[Lemma~2.1 and Proposition~3.1]{Comp} there are maps
$\OO_X(u_jx)\to V_n$ on $X$ giving a generic basis, with
$s_j-C_0\le u_jd_x\le s_j$. For any rank-$i$ projection, some $i$
basis vectors have independent images. After twisting by $-Z$, their
sections give a direct sum over $k$ in the projected image from $Y$.
On each selected line Riemann--Roch gives
\[
 h^0(X,\OO_X(u_jx-Z))\ge s_j-C_0-\deg_k Z+\chi_k(\OO_X).
\]
Applying the lemma to $V_n^\vee$ gives independent rows
$V_n\to\OO_X(u'_jx)$ with $0\le s_j\le u'_jd_x\le s_j+C_0$.
Each target has at most $u'_jd_x+h^0(X,\OO_X)$ sections.
Using the first $i$ rows on all of $H^0(X,V_n)$ gives the upper bound in
\[
 S_i-Ci\le m_i^Y(n)\le m_i^X(n)\le S_i+Ci .
\]
The cubic gives $i-1\ge i/2$ for $i\ge2$, so the order $O(i)$
for the difference is sharp. Restriction from $H^0(Y,B_n)$ to $R_n$
costs at most $\delta_n$ by \eqref{eq:loss}. This gives the
comparison in \cite[Theorem~1.1]{Comp},
\[
 S_i-Ci-\delta_n\le w_i(n)\le S_i+Ci .
\]
To control the loss, apply Proposition~\ref{prop:small} with $j=0$,
$d=1$ and $p=\lfloor n/r\rfloor$. Since $M\ge(r^r)^p$, this gives
\[
 \frac{\delta_n}{M}\le C'(1+p)^{j_0}(1-r^{-r})^p=o(1).
\]
For fixed $0<\beta_0\le1$ this yields $\delta_n=o(i)$ uniformly
for $i\ge\beta_0 M$. Hence $w_i(n)=S_i+O(i)$ in this
range. For related comparisons of minima and slopes, see
\href{https://doi.org/10.5802/pmb.20}{Chen (2018)} on arithmetic curves
and \href{https://arxiv.org/abs/2510.26984}{Bost--Paulin (2025)}
over global function fields. No other proof here uses the slope comparison.

\subsection{A variational consequence}
Put $w_0(n)=0$. For a real parameter $\lambda>0$ consider
\[
 \mathcal D_n(\lambda)=M^{-1}\min_{0\le i\le M}
                 \{w_i(n)+\lambda(M-i)\}.
\]
This is the cost of retaining $i$ directions at their minimum
dimension and paying $\lambda$ for each discarded direction.
We call the following subspace minimum the \emph{hull} at price
$\lambda$. Write
$A_n:k^{m^n}\to F^M$ for the restricted tensor map. Then
\begin{equation}\label{eq:price}
 M\mathcal D_n(\lambda)=
 \min_{U\le_k k^{m^n}}
 \big\{\codim_k U+\lambda\dim_F\spann_F(A_n U)\big\}.
\end{equation}
Indeed, given $U$, take $L=\spann_F(A_nU)$ and
$i=\codim_F L$. The dimension lost by restricting $R_n$ to $L$
is at least $w_i(n)$ and at most $\codim_k U$.
Conversely, take a maximizing $L$ in \eqref{eq:w} and set
$U=A_n^{-1}(L)$. This gives the reverse inequality. Only ordinary
constant input subspaces are used in \eqref{eq:price}.

\begin{corollary}\label{cor:price}
Uniformly in $\lambda>0$ one has
\[
 1-O(n^{-1/2})\le
 \frac{\mathcal D_n(\lambda)}{\min(\lambda,H_n)}
 \le 1+O(n^{-1}).
\]
The order $n^{-1/2}$ on the left is necessary.
\end{corollary}
\begin{proof}
By \eqref{eq:rankedsums}, the cost is at least
$M^{-1}\sum_w\min(\lambda,h(a_w))$. For $x\ge0$,
\[
 \left|\frac{\min(\lambda,x)}{\min(\lambda,H_n)}-1\right|
 \le |x/H_n-1|.
\]
Average the estimate in the proof of the lower bound, using
\eqref{eq:selected} with $i=M$. The upper bound follows by taking
$i=0$ and $i=M$ and using Theorem~\ref{thm:main}. For \eqref{eq:split}
with $d=1$, $n=2s$ and $\lambda=s+1$ the cost is
$1+s-\tfrac12\Exp|J-s|$, proving sharpness.
\end{proof}

\appendix
\section{A word proof of the uniform first-order estimate}\label{sec:words}

Here is a second proof of \eqref{eq:mixed} for $d\ge1$, independent
of the bundle argument. This estimate suffices for the upper flag.
The sharper integer-base expansion in Corollary~\ref{cor:bases}
also uses \eqref{eq:coarse} from Proposition~\ref{prop:small}.
It uses the subsequence methods of \cite{SSG} and interpolation on
$d$ fixed rays. The interpolation step matters when $j$ is arbitrarily
large compared with $u$.

\subsection*{A common threshold for Hilbert polynomials}
Work in $A=\bigoplus_{j\ge0}D^jT^j$ and order the $m$ input letters.
For a word $w$ let $z_w$ be the corresponding column tensor. Define
the following graded ideal, with comparisons in lexicographic order
at fixed word length,
\[
 (J_w)_j=\left\{\xi T^j:\ \xi\in D^j,\quad
      \xi z_w\in\sum_{v<w}D^j z_v\right\}.
\]
Multiplication by a homogeneous element of $A$ preserves the condition.
When adjoining $z_w$, the map $\xi T^j\mapsto \xi z_w$ onto the new
successive quotient has kernel $(J_w)_j$. If $z_w=0$ then $J_w=A$
and that quotient vanishes. Summing gives
\begin{equation}\label{eq:ideals}
 r^u G(u,j)=\sum_{|w|=u}\dim_k(A/J_w)_j.
\end{equation}
If $w$ is a subsequence of $w'$, insert the same intervening letters
in every word of a relation for $w$. Strict lexicographic comparison
is preserved, so $J_w\subseteq J_{w'}$.

There are only finitely many distinct $J_w$. Otherwise choose an
infinite sequence of words with pairwise distinct ideals. By Higman's
lemma \cite{Higman} there is an infinite subsequence increasing in
the subsequence order. The corresponding ideals give an infinite
strictly ascending chain in the noetherian ring $A$. By the Hilbert
polynomial theorem applied to the finitely many quotients in
\eqref{eq:ideals}, there is a common $J_*$ such that for each $u$,
$G(u,j)$ agrees with a polynomial $q_u(j)$ for $j\ge J_*$.
The identity columns and coordinate containment give
\[
 h(j)\le G(u,j)\le h(j+u).
\]
For each fixed $u$, comparison as $j\to\infty$ shows that $q_u$
has degree $d$ with leading coefficient exactly $c$.

\subsection*{A one-variable count}
For any fixed finite list of columns over $F$, the dimension over $k$
of the span of its products of length $u$ is eventually a finite sum
of terms $s^u p_s(u)$, with $s$ positive integers and $p_s$ polynomials.
This follows from \cite[Corollary 7.2.9 in arXiv:1409.1670v3]{SSG}. We recall a direct
argument for this case. For related formal-language and equivariant
Hilbert-series methods see \cite{KLS,NR}.

Call a word dependent if its column tensor belongs to the $k$-span
of earlier words of that length. Dependent words form an upward
closed set in the subsequence order, hence are detected by containment
of one of finitely many words by Higman's lemma. As a word is read,
track for each forbidden word the length of the longest prefix already
matched as a subsequence. These finitely many counters update
deterministically and never decrease. The matrix counting transitions
by letters is upper triangular in any order extending the coordinatewise
order of states. Its diagonal entries count letters fixing the state, hence are integers
between zero and the size of the input alphabet.
The number of words ending in states with no completed match is
the dimension in question, by lexicographic elimination.
Taking matrix powers over $\mathbb Q$ gives the stated form, since
zero eigenvalues contribute only at bounded lengths.

\subsection*{Interpolation}
For a fixed integer $a\ge0$ replace every column of $\pi$ by its
multiples by the members of a $k$-basis of $D^a$. The length-$u$
image of this enlarged list is exactly $D^{au}R_u$. Thus the preceding
count applies to $r^uG(u,au)$. By Corollary~\ref{cor:ray} the largest
base with nonzero coefficient is $r$, and the polynomial multiplying
$r^u$ has degree $d$ with leading coefficient $c(a+1/r)^d$.
Consequently
\[
 G(u,au)=c(au+u/r)^d+O_a(u^{d-1})
 \qquad (u\longrightarrow\infty).
\]

For $u\ge\max(1,J_*)$ the polynomial
\[
 \Psi_u(x)=u^{1-d}\big(q_u(ux)-c(ux+u/r)^d\big)
\]
has degree at most $d-1$ because the highest coefficients cancel.
Its values at $1,\ldots,d$ are uniformly bounded. Interpolation at
these fixed nodes gives $|\Psi_u(x)|\le C(1+x)^{d-1}$ for every $x\ge0$.
Substituting $x=j/u$ proves \eqref{eq:mixed} for $j\ge J_*$.
For the finitely many smaller $u$ use the common leading coefficient
of $q_u$. Finally, for $j<J_*$ use
$G(u,0)\le G(u,j)\le G(u,J_*)$ and the ray $a=0$.
This proves the uniform estimate in all ranges.

\subsection*{The lower exponential terms}
Combining the word count with the geometric argument also identifies
the possible bases occurring in the correction to $Q$.

\begin{corollary}\label{cor:bases}
There is a common $u_0$ and there are polynomials $p_{s,j}$, all zero
for $j\ge j_0$, such that for every $u\ge u_0$ and $j\ge0$,
\[
 \dim_k D^jR_u=r^u Q(u,j)+\sum_{s=1}^{r-1}s^u p_{s,j}(u).
\]
\end{corollary}
\begin{proof}
Fix $j<j_0$ and order a basis of $D^j$. Order the products $\xi z_w$
first by basis member $\xi$ and then by word $w$. For each fixed $\xi$,
dependence on preceding products is again preserved by inserting
letters in $w$, since the same insertion can be made in each term
of a relation. The counting argument therefore applies separately
to each $\xi$. Summing gives an eventual expansion with positive
integer bases at most $m$, which may exceed $r$. Subtract
$r^uQ(u,j)$ and combine equal bases. For $r\ge2$ the remainder is
$O_\eta((r\eta)^u)$ by \eqref{eq:coarse}. If the largest remaining
base were $s\ge r$, division by $s^u$ would force its nonzero
polynomial to tend to zero. Thus all bases above $r$ vanish and the
coefficient at $r$ is exactly $Q(u,j)$. For $r=1$ we have $\EE=\LL$,
so $Q(u,j)=\chi(Y,\LL^{u+j})=h_{\rm poly}(u+j)$, where
$h_{\rm poly}$ is the Hilbert polynomial of $Y$. Indeed,
$Q(0,j)=h(j)$ for $j\ge j_0$ by \eqref{eq:exact}, so
$Q(0,T)=h_{\rm poly}(T)$ as polynomials. Thus
$G(u,j)=h(u+j)$ eventually equals $Q(u,j)$.
Take the maximum of the finitely many starting
lengths for $j<j_0$ and use \eqref{eq:exact} for the rest.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:mixed}]
Divide the corollary by $r^u$. There are only finitely many nonzero
polynomials, so any $\rho>(r-1)/r$ with $\rho<1$ absorbs them in
\eqref{eq:exponential}, after enlarging the constant for the finite
initial range with $j<j_0$. Corollary~\ref{cor:endpoint} proves
optimality for $r\ge2$.
\end{proof}

\section{The fixed-twist comparison in characteristic zero}\label{sec:prior}

We give a separate deduction of the expansion in
Corollary~\ref{cor:bases} for each fixed $j\ge0$ in characteristic
zero. This argument uses the rank decomposition of Sam and Snowden.
It uses neither the word count nor Proposition~\ref{prop:small}.

\paragraph{The image and its Euler class.}
Work over $\mathbb C$. Fix $E=\mathbb C^m$ and let $V$ vary over
finite-dimensional complex vector spaces. In this appendix $D^j$
denotes the image of the degree-$j$ Pl\"ucker forms in
$H^0(Y,\LL^j)$, which agrees with the earlier space by generic
evaluation for integral $Y$. Set
$A(V)=\operatorname{Sym}(E\otimes V)$. Here $A$ denotes a twisted
commutative algebra in polynomial functors. On $Y$ put
$\mathcal B(V)=\operatorname{Sym}(\EE\otimes V)$. Define
\[
 \mathbf H_j^a(V)=H^a(Y,\LL^j\otimes\mathcal B(V)),\qquad
 \mathbf R_j=\operatorname{im}\big(D^j\otimes A\longrightarrow \mathbf H_j^0\big).
\]
The arrow multiplies the prescribed determinant sections by the
column sections. The functor $\mathbf R_j$ is generated by the finite space
$D^j$. Each $\mathbf H_j^a$ is a finitely generated $A$-module as well.
Indeed $\LL^j\otimes\mathcal B$ is a quotient of
$\LL^j\otimes A_Y$, where $A_Y=\OO_Y\otimes A$, hence is finitely
generated over $A_Y$. Apply \cite[Proposition 2.10 and Corollary 2.11]{SSM}
to the proper
map $Y\to\operatorname{Spec}\mathbb C$ and the constant bundle $E$.
Only $0\le a\le d$ occur. Write $K(A)$ for the Grothendieck group
of finitely generated modules and put $C_j=\sum_a(-1)^a[\mathbf H_j^a]$.

Let $\iota:Y\hookrightarrow\gr_r(E)$ be the inclusion, $\mathcal Q_r$
the tautological quotient and $\pi_r$ the structure map.
The closed immersion has exact pushforward and
$\iota^*\mathcal Q_r=\EE$. By the projection formula,
\[
 C_j=
 \big[R\pi_{r*}(\iota_*\LL^j\otimes
       \operatorname{Sym}(\mathcal Q_r\otimes V))\big]
 =i_r([\iota_*\LL^j]).
\]
The last equality is the definition of $i_r$ in \cite[Section 6.6]{SSM}.
Here the class on the Grassmannian is a coherent sheaf class.
All identities can be taken separately in each homogeneous degree.

\paragraph{The difference is supported in ranks below $r$.}
Write $\mathcal J_s$ for the ideal of $(s+1)$-minors in $A$,
as in \cite[Section 2.2]{SSM}. We show that
$\mathbf H_j^0/\mathbf R_j$ and the $\mathbf H_j^a$ for $a>0$ are killed by powers of
$\mathcal J_{r-1}$. First evaluate at $V_0=\mathbb C^r$.
The relative spectrum
\[
 Z=\operatorname{Spec}_Y\mathcal B(V_0)
 \xrightarrow{\ f\ }\operatorname{Spec} A(V_0)
        =\operatorname{Hom}(E,V_0^*)
\]
parametrizes a quotient in $Y$ and a linear map factoring through
it. It is closed in the product of $Y$ with the affine target,
so $f$ is proper. For the projection $g:Z\to Y$, the modules
$\mathbf H_j^a(V_0)$ correspond to $R^a f_*(g^*\LL^j)$ on the affine target.
Indeed $g$ is affine with $g_*\OO_Z=\mathcal B(V_0)$.

On the open set of surjections, a map $E\to V_0^*$ determines a
unique quotient point of $\gr_r(E)$. In families the induced map
between the two rank-$r$ quotient bundles is a surjection, hence an
isomorphism. Thus over this open set $f$ is the base change of
$\iota$ by the quotient-point morphism, in particular a closed
immersion. Its higher direct images vanish there. Since $D^j$
generates $\LL^j$ (including $j=0$), the map defining $\mathbf R_j(V_0)$
surjects locally there as well. Indeed pushforward by a closed
immersion is exact and its structure sheaf is a quotient of the
ambient one.

Let $\mathbf T$ be any of the indicated error modules. The preceding paragraph
places the support of $\mathbf T(V_0)$ inside the zero set of the $r$-minors.
It is finite over the noetherian ring $A(V_0)$, so the radical of
its annihilator contains $\mathcal J_{r-1}(V_0)$. Some power of
that ideal kills $\mathbf T(V_0)$. To transfer the exponent to the functor,
Cauchy's formula gives the decomposition
\[
 \mathbf H_j^a(V)=\bigoplus_{\ell(\lambda)\le r}
 H^a(Y,\LL^j\otimes\mathbb S_\lambda\EE)\otimes\mathbb S_\lambda V .
\]
In characteristic zero the decomposition into Schur functors is
exact degree by degree. Each displayed Schur functor is nonzero
at $V_0$. Evaluation at $V_0$ therefore detects zero on subquotients
of $\mathbf H_j^a$, as in \cite[Section 2.2, proof of Theorem 2.1]{SSM}.
In particular it detects zero
on $\mathcal J_{r-1}^e \mathbf T$, the \emph{image} of multiplication in
$\mathbf T$. Evaluation preserves images and tensor products, so the same
exponent $e$ kills $\mathbf T$ as an $A$-module.

\paragraph{Rank projection.}
The rank-$s$ projection on $K(A)$ takes derived sections supported
in ranks at most $s$, then derived saturation away from ranks below $s$
\cite[Sections 4.2 and 6.1, Proposition 4.17 and Theorem 6.10]{SSM}.
For $s\ge r$, the error module $\mathbf T$ belongs to the Serre
subcategory of ranks below $s$. It has an injective resolution in
that subcategory by ambient injectives \cite[Corollary 4.20]{SSM}.
Hence the first operation fixes $\mathbf T$
\cite[Proposition 4.2]{SSM}, and the second gives zero since
localization kills the resolution term by term.
By \cite[Theorem 6.19 and (6.19a)]{SSM}, these projections select
the summands indexed by $s$ in the decomposition by the maps $i_s$.
Consequently
\[
 [\mathbf R_j]-C_j=-[\mathbf H_j^0/\mathbf R_j]-\sum_{a>0}(-1)^a[\mathbf H_j^a]
 \ \in\ \bigoplus_{s<r}\operatorname{im}
 \big(\Lambda\otimes K(\gr_s(E))\xrightarrow{\ i_s\ }K(A)\big),
\]
where $\Lambda$ is the ring of symmetric functions. In particular
the rank-$r$ component of $[\mathbf R_j]$ is $i_r([\iota_*\LL^j])$
and all higher components vanish.

\paragraph{Direct extraction of the coefficients.}
Let $\mathrm{ml}_u$ take the dimension of the weight $(1,\ldots,1)$
space after evaluation on $\mathbb C^u$. This operation is additive
on $K(A)$ because taking a torus weight is exact. On a complex it
takes the alternating sum of these dimensions. In
$\mathcal B(\mathbb C^u)$ the weight selects degree one in each
of $u$ copies of $\EE$, giving $\EE^{\otimes u}$. On $\mathbf R_j$
it therefore selects the image of $D^j\otimes E^{\otimes u}$ in
global sections. Denote this last image by $D^jR_u$ also after
base change, even if the scheme is no longer integral. Then
\begin{equation}\label{eq:ml}
 \mathrm{ml}_u([\mathbf R_j]-C_j)
 =\dim_{\mathbb C} D^jR_u-\chi(Y,\EE^{\otimes u}(j)).
\end{equation}

By the rank decomposition it suffices to evaluate $\mathrm{ml}_u$ on
$s_\lambda i_s([\mathcal G])$, where $\mathcal G$ is coherent on
$\gr_s(E)$ and $s_\lambda$ is a Schur function of degree
$v=|\lambda|$. Write $f^\lambda$ for the dimension of the associated
Specht module. The value is zero for $u<v$. For $u\ge v$ it is
\begin{equation}\label{eq:schur}
 \mathrm{ml}_u\big(s_\lambda i_s([\mathcal G])\big)
 =\binom uv f^\lambda
 \chi\big(\gr_s(E),\mathcal G\otimes\mathcal Q_s^{\otimes(u-v)}\big).
\end{equation}
Indeed, multiplication by $s_\lambda$ tensors with $\mathbb S_\lambda$.
All weights are nonnegative, so exactly $v$ of the $u$ coordinates
supply the multilinear weight of this factor. Each choice contributes
$f^\lambda$ by Schur--Weyl duality. Each remaining coordinate supplies
one copy of $\mathcal Q_s$ in the symmetric algebra defining $i_s$.
Taking the alternating sum in the derived pushforward gives the
Euler characteristic in \eqref{eq:schur}.

For $s>0$, tensoring by $\mathcal Q_s$ acts on the rational
Grothendieck group as $sI$ plus a nilpotent operator, by the support
filtration of Lemma~\ref{lem:euler} on $\gr_s(E)$. Starting with
$[\mathcal G]$, the binomial expansion gives
$\chi(\mathcal G\otimes\mathcal Q_s^{\otimes t})=s^t P_{\mathcal G}(t)$
for $t\ge0$ and a rational polynomial $P_{\mathcal G}$.
Thus the contribution in \eqref{eq:schur} is $s^u$ times the polynomial
$s^{-v}\binom uv f^\lambda P_{\mathcal G}(u-v)$.
For $s=0$ the quotient bundle is zero, so only $u=v$ can contribute.
There are finitely many generators in the expression for
$[\mathbf R_j]-C_j$. Summing and using Lemma~\ref{lem:euler} in
\eqref{eq:ml} gives, for all sufficiently large $u$,
\[
 \dim_{\mathbb C}D^jR_u=r^u Q(u,j)+\sum_{s=1}^{r-1}s^u p_{s,j}(u),
 \qquad p_{s,j}\in\mathbb Q[u].
\]

\paragraph{Change of field.}
Over any characteristic-zero field descend the closed subscheme of
the Grassmannian to a finitely generated subfield of the ground field
using finitely many equations. The restricted universal quotient,
its determinant and the maps from the ambient generators descend
with it. For each $u,j$, cohomology and the images of those maps
commute with field extension. Embed the subfield into $\mathbb C$
and compare dimensions over both extensions. The complex argument
used only the projective subscheme and its section images, so it does
not require geometric integrality. It supplies no common threshold
as $j$ varies.

\section*{Research process and verification}\label{sec:methods}
\begingroup\small
\noindent\textbf{Origin.} Apollo Huang, the sole human contributor, chose the
questions and directed the revisions. The starting point was a study of
tensor growth in \href{https://github.com/constantterm/gln/tree/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/GaussianModel}{GaussianModel}
in \emph{constantterm/gln} (revision 2e2c0bfdd88e). The arguments
here are independent of that project's formal verification.

\smallskip\noindent\textbf{Mathematical development.}
Huang made extensive use of OpenAI Codex (GPT-6.3 Astra)
to formulate results, develop proofs and examples, search the literature,
write and revise the text, and produce Python checks.
This work included the mixed Hilbert estimate,
the construction of one flag for all ranks and the sharpness examples.

\smallskip\noindent\textbf{Automated review.}
Anthropic Claude Fable 5.2 generated the review reports for the first version and supplied
additional tests. One report proposed bounding the loss on the discarded
subspace, giving \eqref{eq:dual}. Subsequent work with Codex gave the sharp
range near full rank. A later report flagged an ambiguity in a Hilbert
series formula and suggested extracting coefficients directly.
Codex developed this argument in \eqref{eq:ml}--\eqref{eq:schur}.

\smallskip\noindent\textbf{Revision.}
A subsequent question about singular curves prompted the exact
normalization comparison in Section~\ref{sec:curve}. OpenAI Codex
developed its proof and prepared additional finite checks. Further
AI-assisted review prompted clarifications about Frobenius pullback
and the line maps on the normalization.

\smallskip\noindent\textbf{Limits.} No independent human peer review or formal verification
is claimed. The programs test finite examples and cannot certify the general proofs.
\par\noindent\textbf{Code and outputs.}
The \href{https://github.com/apolloh0/projection-dimensions/tree/d5d32e068a55cbb72a07d308876fc92a3b551335}{seven programs for this paper},
including \texttt{check\_normalization.py} for Section~\ref{sec:curve},
are archived with their outputs in Apollo Huang,
\emph{Finite calculations for projection dimensions of tensor powers and the refined slope theorem},
v1.1.0 (Zenodo, 2027),
\href{https://doi.org/10.5281/zenodo.25864244}{10.5281/zenodo.25864244}.
\par\endgroup

\par\vfill
\noindent{\footnotesize\color{tone}This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.\par}
\end{document}